\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[unicode,colorlinks=true,allcolors=blue,pdftitle={Alternating projections in finite codimension: a comparison principle and a counterexample},pdfsubject={The positive cone of l2 and the distinction between codimensions two and three}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}

\newtheorem{corollary}[theorem]{Corollary}
\title{On the higher codimension moment problem in the sequence space $\ell_2$}
\author{Stoyan Apostolov, Yuri Dimitrov, Venelin Todorov}
\date{}

\begin{document}
\maketitle

\begin{abstract}
    The moment problem for finite-codimensional subspaces is studied in the sequence space $\ell_2$. It concerns convergence of the method of alternating projections for a closed subspace $V$ of codimension $m$ and the positive cone $S$ in $\ell_2$. A general convergence theorem is established, which implies norm convergence for codimension 2. Rates of convergence are also discussed. A counterexample to norm convergence in codimension 3 is presented and is extended to all finite-codimensions greater than $3.$
\end{abstract}
\section{Introduction}\label{sec:intro}
 {Throughout this introduction we assume that the sets
under consideration are nonempty, that each pair of sets to which
we apply alternating projections has nonempty intersection and that
convergence is understood in norm unless otherwise specified.}

Given a Hilbert space $H$, a nonempty closed convex set $D\subset H$ and $x\in H,$ define the distance function to $D$: $d_D(x)=\inf_{z\in D}\|x-z\|.$ It is well known that the infimum in the definition is attained at  unique point $\tilde z\in D$. The metric projection map $P_D$ returns this point $\tilde x$, i.e. $P_D(x)=\tilde x$ if $\tilde x\in D$ and $d_D(x)=\|x-\tilde x\|$\cite{BC17}. 

Given a pair of  closed convex sets $D_1$ and $D_2$ in $H$, the method of alternating projections seeks to find a point in the intersection of two sets, starting from some initial point \cite{GPR67,BB96,BBL97}. Specifically, let $z\in H$. Define iteratively 
\[z_0:=z,\quad z_{n+1}:=P_{D_1}P_{D_2}(z_n) \text{ for } n\ge 0.\]
One is usually interested in  the question of convergence of the sequence $\{z_n\}_{n=0}^\infty$, also called ''sequence of iterates`` or ''an orbit``. 

Von Neumann's theorem, \cite{vonNeumann}, asserts that the sequence of iterates converges in norm to a point in $D_1\cap D_2$ whenever $D_1$ and $D_2$ are closed subspaces. More precisely, if the initial point is $z_0$, the sequence of iterates converges in norm to $P_{D_1\cap D_2}(z_0).$

 {Even in this case, convergence may be arbitrarily
slow, see \cite{BDH09}.}

Later, Bregman, \cite{Bregman}, showed that for any closed convex sets $D_1$ and $D_2$, $D_1\cap D_2\ne\varnothing$, the sequence  converges weakly to some element of the intersection. 

It was unknown for several decades whether norm convergence always holds. Hundal, \cite{Hundal}, answered this question negatively by producing a counterexample consisting of a convex cone and a subspace in the sequence space $\ell_2.$ See also \cite{MR03,BMR04,Kopecka,BT26}.

 {The relation between the rate of convergence and
regularity of convex sets was studied in \cite{DH08}, while various
notions of regularity and their relation to the strong conical hull
intersection property were investigated in
\cite{BBL99,BBT00,WTY24}.}
Bounded regularity may fail for the positive cone
of $\ell_2$ paired with a hyperplane
\cite{BB93} or with a weakly compact convex set
\cite{DDM25}.

Still, the situation is not clear in many special cases. A particular case of interest, related to applications, is the so-called ''moment problem``. In a basic form, it asks the following: given  a closed finite-codimensional affine subspace  $V$ of $\ell_2$ and $S$ being the positive cone, does the algorithm of alternating projections converge always to a point of $S\cap V$. The answer is ''yes`` if the codimension is $1$, as shown by Bauschke and Borwein, \cite{BB93}, see also \cite{BB96,BST15}. However, codimension $2$ (or greater) is not settled. The authors of \cite{BST15} described it as a ''stubbornly open problem``. 
Recent work in this direction could be found in \cite{BM25}. It was also discussed in \cite{BDDM26}, where  variational projections are considered.

In this note the norm convergence of the moment problem is studied in $\ell_2=\ell_2(\mathbb{N},\R),$ for linear subspaces. A general positive theorem is obtained. For its proof, a useful comparison principle is developed (Lemma \ref{lem:comparison}), which shows that under some circumstances, the question of norm convergence of alternating projections for a couple $\{S,A\}$ is equivalent to the same question for another couple $\{S,B\}.$ We think this principle might be of independent interest.
\begin{theorem}\label{thm:convergence}
Let \(V\) be a closed subspace of \(\ell_2\) of finite codimension \(m\). Let \(C=V^\perp\cap S\) be the cone of nonnegative normals to \(V\), let \(L\) be its linear span and \(r=\dim L\), and let \(I\) be the set of indices at which some element of \(C\) does not vanish.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:conv} Suppose that \(I\) is finite, or that the space \(V^\perp\cap L^\perp\)  has an orthonormal basis whose vectors have pairwise disjoint supports. Then every orbit converges in norm to a point of \(V\cap S\).
\item\label{it:rate} If \(I\) is finite, convergence is geometric, uniformly on bounded subsets of \(S\). There is \(q\in(0,1)\) such that
\[
 \norm{(P_SP_V)^nx-x_\infty}\le\sqrt{\frac{1+q}{1-q}}\,q^n\norm x\qquad(x\in S,\ n\ge0),
\]
where \(x_\infty=\lim_n(P_SP_V)^nx\). If \(I\) is infinite, even the distance to \(V\cap S\) fails to tend to zero uniformly on the unit ball of \(S\). For every \(n\ge0\),
\[
 \sup_{x\in S,\ \norm x\le1}d_{V\cap S}((P_SP_V)^n x)=1 .
\]
\item\label{it:low} The hypothesis of \ref{it:conv} is satisfied whenever \(m-r\le1\), and also whenever \(m\le2\). Consequently, in codimension at most two every orbit converges in norm to a point of \(V\cap S\).
\end{enumerate}
\end{theorem}

In codimension three, Theorem~\ref{thm:convergence} leaves open only the case of a ray \(C=\R_+c\) with \(c\) of infinite support. The following counterexample is proposed.
\begin{theorem}\label{thm:counterexample}
For every \(c\in S\) of infinite support one can find a closed subspace \(V\) of codimension three and distinct coordinate unit vectors \(e_{n_1},e_{n_2},\dots\) such that
\[
 V\cap S=\{0\},\qquad V^\perp\cap S=\R_+c,\qquad
 \lim_{i\to\infty}\Big(\inf_{m\ge0}\norm{(P_SP_V)^m e_{n_i}}\Big)=1 .
\]
\end{theorem}
Thus for a single fixed subspace there are orbits converging weakly to zero with arbitrarily small loss of norm. 
This in particular gives one more counterexample to the norm convergence of alternating projections on closed convex sets in Hilbert spaces.

 The comparison principle is used to extend this counterexample to higher codimensions in Corollary \ref{cor:higher}.

\textbf{AI disclosure}. The proofs of the results, as well as the extent to which they hold, were found by AI systems. The role of the authors was to understand it, verify it, and improve the exposition. The authors take full responsibility of the text.



\section{The Comparison Principle}\label{sec:comparison}
For a nonempty closed convex set \(D\) in a Hilbert space, we denote by $d_D$ the distance function to $D$: $d_D(x)=\inf_{z\in D}\|x-z\|$ and by $P_D$ the metric projection: $P_D(x)=y$ if $y\in D$ and  $d_D(x)=\|x-y\|.$ It is well known that $P_D$ is well defined operator for closed convex subsets $D$ of a Hilbert space. Next we list some of its properties:

\begin{lemma}\label{lem:projections}
Let \(D\) be a nonempty closed convex set in a Hilbert space.  For all points \(x,y\) and all \(z\in D\),
\begin{align}
 \ip{x-P_Dx}{z-P_Dx}&\le0, \tag{P1}\label{eq:P1}\\
 \norm{P_Dx-P_Dy}^2&\le\ip{x-y}{P_Dx-P_Dy}, \tag{P2}\label{eq:P2}\\
 \norm{P_Dx-z}^2&\le\norm{x-z}^2-d_D(x)^2 . \tag{P3}\label{eq:P3}
\end{align}
In particular \(P_D\) is nonexpansive, i.e. $\|P_Dx-P_Dy\|\le \|x-y\|.$
\end{lemma}

\begin{proof}
These properties are all well known. We consider only the third.  Using \eqref{eq:P1} we obtain \begin{align*}\norm{x-z}^2&=\norm{(x-P_Dx)+(P_Dx-z)}^2=\|x-P_Dx\|^2+\|P_Dx-z\|^2+2\ip{x-P_Dx}{P_Dx-z}\\&\ge d_D(x)^2+\|P_Dx-z\|^2.\end{align*}
\end{proof}
\begin{lemma}\label{lem:basic}
Let \(X,Y\) be closed convex sets in a Hilbert space \(H\).
For every \(x\in H\) and \(z\in X\),
\begin{equation}\label{eq:basic}
\begin{aligned}
 \norm{P_XP_Yx-z}^2-\norm{x-z}^2
 &\le 2d_Y(x)d_Y(z)-d_Y(x)^2-d_Y(P_XP_Yx)^2\\
 &\le d_Y(z)^2-d_Y(P_XP_Yx)^2 .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Since \(P_Yx\in Y\), we have
\[
 d_X(P_Yx)=\norm{P_Yx-P_XP_Yx}\ge d_Y(P_XP_Yx).
\]
Using this and  \eqref{eq:P3} for \(D\to X,\ x\to P_Yx,\ z\to z\),
\begin{align}\label{ineqnew}
\nonumber \norm{P_XP_Yx-z}^2
 &\le \norm{P_Yx-z}^2-d_X(P_Yx)^2\le \norm{P_Yx-z}^2-d_Y(P_XP_Yx)^2\\
 &=\norm{x-z}^2-\norm{x-P_Yx}^2
   -2\ip{x-P_Yx}{P_Yx-z}-d_Y(P_XP_Yx)^2.
\end{align}
By \eqref{eq:P1} for \(D\to Y, \ z\to P_Yz\) and the Cauchy--Schwarz inequality,
\begin{align*}
 -\ip{x-P_Yx}{P_Yx-z}&
= \ip{x-P_Yx}{z-P_Yx}=\ip{x-P_Yx}{z-P_Yz}+\ip{x-P_Yx}{P_Yz-P_Yx}\\&
 \le \ip{x-P_Yx}{z-P_Yz}
 \le \norm{x-P_Yx}\norm{z-P_Yz}=d_Y(x)d_Y(z).
\end{align*}
Applying this in \eqref{ineqnew}, we obtain 
\[\|P_XP_Yx-z\|^2\le \|x-z\|^2-d_Y(x)^2+2d_Y(x)d_Y(z)-d_Y(P_XP_Yx)^2.\]
This proves the first inequality in \eqref{eq:basic}.
The second follows by completing the square.
\end{proof}
Norm convergence is \emph{universal} for \(S,A\) if every orbit converges in norm to a point of \(S\cap A\).\begin{lemma}[Comparison principle]\label{lem:comparison}
Let \(S,A,B\) be nonempty closed convex sets in a Hilbert space \(H\)
with \(S\cap A\ne\varnothing\).
Suppose \(d_A\asymp d_B\) on \(S\), that is,
\[
 K^{-1}d_B(x)\le d_A(x)\le Kd_B(x)
\]
for some \(K\ge1\) and all \(x\in S\).
Then \(S\cap A=S\cap B\), and norm convergence is universal for
\(S,A\) if and only if it is universal for \(S,B\).
\end{lemma}

\begin{proof}Clearly $d_A\asymp d_B$ implies that if $d_A(x)=0$ then $d_B(x)=0$ and conversely. Thus $S\cap A=S\cap B.$

Suppose that norm convergence is universal for \(S,A\).
Let \(y_0\in H\) and put \(y_{j+1}=P_SP_By_j\),
\(b_j=d_B(y_j)\) for \(j\ge0\).
Fix \(z\in S\cap B\).
By the first inequality in \eqref{eq:basic} applied to $X\to S, \ Y\to B, \ x\to y_j, \ z\to z$,
\[
 \norm{y_{j+1}-z}^2-\norm{y_j-z}^2
 \le 2d_B(y_j)d_B(z) -b_j^2-b_{j+1}^2=-b_j^2-b_{j+1}^2.
\]Summing over $j$ (and simplifying) gives
 \(\sum_{j=0}^{\infty}b_j^2\le\norm{y_0-z}^2\).

Fix \(k\ge1\) and put \(x_0=y_k\), \(x_{i+1}=P_SP_Ax_i\) for \(i\ge0\).
By the second and the first inequalities
in \eqref{eq:basic}, respectively,\begin{align*}
 \norm{x_{i+1}-y_{k+i}}^2-\norm{x_i-y_{k+i}}^2
 &\le d_A(y_{k+i})^2-d_A(x_{i+1})^2
 \le K^2b_{k+i}^2-d_A(x_{i+1})^2,\\
 \norm{x_{i+1}-y_{k+i+1}}^2-\norm{x_{i+1}-y_{k+i}}^2
 &\le 2b_{k+i}d_B(x_{i+1})-b_{k+i}^2-b_{k+i+1}^2\\
 &\le 2Kb_{k+i}d_A(x_{i+1})-b_{k+i}^2-b_{k+i+1}^2,
\end{align*}
where we used that \(y_{k+i},x_{i+1}\in S\) and $d_A\asymp d_B$ on $S$.
Adding and completing the square, we obtain
\begin{equation*}
 \norm{x_{i+1}-y_{k+i+1}}^2-\norm{x_i-y_{k+i}}^2
 \le (2K^2-1)b_{k+i}^2-b_{k+i+1}^2-(d_A(x_{i+1})-Kb_{k+i})^2\le (2K^2-1)b_{k+i}^2-b_{k+i+1}^2.
\end{equation*}
Summing over \(i=0,\ldots,n-1\) and using that \(x_i=y_{k+i}\) for $i=0$,
we obtain
\begin{equation}\label{eq:tail}
\begin{aligned}
 \norm{x_n-y_{k+n}}^2
 &\le b_k^2-b_{k+n}^2+2(K^2-1)\sum_{i=0}^{n-1}b_{k+i}^2
 \le (2K^2-1)\sum_{i=0}^{\infty}b_{k+i}^2.
\end{aligned}
\end{equation}

As the series \(\sum_{j=0}^{\infty}b_j^2\) is convergent,  given \(\varepsilon>0\), by \eqref{eq:tail} we can choose \(k\)
such that \(\norm{x_n-y_{k+n}}<\varepsilon/3\) for every \(n\ge0\).
Since \((x_n)\) converges in norm (by the universal norm convergence on $S,A$), for all sufficiently large \(m,n\),
\[
 \norm{y_{k+m}-y_{k+n}}
 \le \norm{y_{k+m}-x_m}+\norm{x_m-x_n}+\norm{x_n-y_{k+n}}
 <\varepsilon.
\]
Thus \((y_n)\) is Cauchy and hence converges in norm.
Since \(y_n\in S\) for \(n\ge1\) and
\(\norm{y_n-P_By_n}=b_n\to0\), both \((y_n)\) and \((P_By_n)\)
converge in norm to the same point of \(S\cap B\).
The same holds for orbits beginning with \(P_S\), by omitting
the initial point.
Interchanging \(A,B\) proves the converse.
\end{proof}
\section{Codimension reduction and norm convergence}\label{sec:normals}
We will use the standard notions of inequalities between vectors, absolute values \(|x|\) and positive parts \(x_+\): they are understood coordinatewise. The support of $x$, \(\supp x\) is the set of indices at which \(x\) does not vanish.

Let \(V\) be a closed subspace of finite codimension \(m\) and $S$ be the positive cone. As in Theorem~\ref{thm:convergence}, put
\[
 C=V^\perp \cap S,\qquad L=\spn C,\qquad r=\dim L,\qquad I=\bigcup_{c\in C}\supp c .
\]
Every point of \(V\cap S\) vanishes on \(I\), being nonnegative and orthogonal to each \(c\in C\). The space \(V^
\perp\cap L^\perp\)  has dimension \(m-r\).
\begin{proposition}[Codimension reduction]\label{lem:reduction}
Suppose \(C\ne\{0\}\). Then the relative interior of $C$ is nonempty (i.e. the interior of $C$ as a subset of $L$).  For any \(c\) in the relative interior of \(C\) put
$ \widetilde V=V\oplus(L\cap c^\perp).$
Then
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item \(\operatorname{codim}\widetilde V=m-r+1\) and \(\widetilde V^\perp\cap S=\R_+c\).
\item \(\widetilde V\cap S=V\cap S\) and norm convergence is universal for \(S,V\) if and only if
it is universal for \(S,\widetilde V\).
\end{enumerate}
\end{proposition}\begin{proof}
The relative interior of \(C\) is nonempty, since it contains all
strictly positive linear combinations of a basis of \(L\) chosen in \(C\). Take any such $c$.
As \(C\) contains no line, \(c\ne0\). We may assume that \(\norm c=1\).

Since \(\dim(L\cap c^\perp)=r-1\) and $V\cap L=\{0\}$, we have
\(\operatorname{codim}\widetilde V=m-r+1\).
Moreover, since \(C\subset L\),
\[
 \widetilde V^\perp\cap S=V^\perp\cap (L\cap c^\perp)^\perp\cap S=C\cap(L^\perp\oplus \R c)
 =C\cap\R c=\R_+c.
\]
This proves \textup{(i)}.

For some \(0<\varepsilon\le1\) we have \(c+\varepsilon v\in C\)
whenever \(v\in L\) and \(\norm v\le1\).
Observe that for any closed subspace $U\subseteq \ell_2$ and $z\in \ell_2$, $\|P_Uz\|=\sup_{u\in U,\, \|u\|\le 1}|\ip{z}{u}|$. Moreover, for any $v\in L, \ \|v\|\le 1$ and $x\in S$ we have $\ip{c-\varepsilon|v|}{x}\ge 0$ and so $\ip{c}{x}\ge \varepsilon\ip{|v|}{x}\ge \varepsilon|\ip{v}{x}|$.
Thus for every \(x\in S\),
\begin{equation}\label{twoineqcomp}
 \varepsilon\norm{P_Lx}
 =\varepsilon\sup_{v\in L,\,\norm v\le1}|\ip vx|
 \le\ip cx\le\norm{P_Lx}.
\end{equation}
One directly checks \(V\oplus L=\widetilde V\oplus\R c \), so by orthogonality,
\begin{align*}
 d_V(x)^2&=\norm{x-P_Vx}^2=\norm{P_Lx+x-P_{V\oplus L}x}^2=\norm{P_Lx}^2+\|x-P_{V\oplus L}x\|^2=\norm{P_Lx}^2+d_{V\oplus L}(x)^2,\\
 d_{\widetilde V}(x)^2&=\norm{x-P_{\widetilde V}x}^2=\norm{\ip cx c+x-P_{V\oplus L}x}^2=\ip cx^2+\|x-P_{V\oplus L}x\|^2=\ip cx^2+d_{V\oplus L}(x)^2.
\end{align*}
Hence by the first inequality in \eqref{twoineqcomp} it follows                 $\varepsilon d_V(x)\le d_{\widetilde V}(x)$,  while by the second inequality in \eqref{twoineqcomp} it follows $d_{\widetilde V}(x)\le d_V(x)$ for all $x\in S.$ These two inequalities imply $d_V\asymp d_{\widetilde V}$ on $S$, so  \textup{(ii)} follows from
Lemma~\ref{lem:comparison}.
\end{proof}\begin{lemma}\label{lem:orbits}
Let \(x_0\in S\) and \(x_{n+1}=P_SP_Vx_n\) for \(n\ge0\).
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:fejer} \(d_V(x_n)\to0\).
\item\label{it:weak} Every orbit converges weakly, and hence
coordinatewise, to a point of \(V\cap S\).
\item\label{it:allorbits} If \((x_n)\) converges in norm for every
\(x_0\in S\), then every orbit converges in norm to its weak limit.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:weak} follows from Bregman's theorem~\cite{Bregman}.
Since \(P_{V^\perp}\) has finite rank and the weak limit $\bar x$ of
\((x_n)\) belongs to \(V\), we have that $(P_{V^\perp}x_n)$ converges strongly to $P_{V^\perp}\bar x=0.$ Thus
\[
 d_V(x_n)=\norm{P_{V^\perp}x_n}\to0,
\]
which proves \ref{it:fejer}. Actually \ref{it:fejer} also follows directly by the second paragraph of the proof of Lemma \ref{lem:comparison}.

After the first projection onto \(S\), every orbit consists of the
points \(x_n\), for some \(x_0\in S\), and the intermediate points
\(P_Vx_n\). Since \(\norm{x_n-P_Vx_n}=d_V(x_n)\to0\),
\ref{it:allorbits} follows.
\end{proof}\begin{proposition}\label{prop:disjoint}
Suppose \(C\ne\{0\}\) and \(V^\perp\cap L^\perp\) has an orthonormal
basis \(b_1,\ldots,b_k\) with pairwise disjoint supports.
Then norm convergence is universal for \(S,V\).
\end{proposition}

\begin{proof}
By Proposition~\ref{lem:reduction} it is equivalent to prove universal norm convergence for $\{S,\widetilde V\}$, where $\widetilde V=V\oplus (L\cap c^\perp)$ with $c$ in the relative interior of $C$, having norm $1$. We have $\widetilde{V}^\perp=(V^\perp\cap L^\perp)\oplus \R c$ so 
\(c,b_1,\ldots,b_k\) is an orthonormal basis of \(\widetilde V^\perp\). 
Let \(x_0\in S\) and \(x_{n+1}=P_SP_{\widetilde V}x_n\) for \(n\ge0\).
By Lemma~\ref{lem:orbits}\ref{it:allorbits}, it suffices to prove
that \((x_n)\) converges in norm.

Suppose first that \(x_0\) is finitely supported.
For each $i=1,2,\ldots,k$ define 
\[
 \alpha_{i,n}=\inf_{j\in \supp b_i}\frac{x_n(j)}{b_i(j)},\quad \beta_{i,n}
 =\sup_{j\in \supp b_i}\frac{x_n(j)}{b_i(j)}
\]
We claim that 
\begin{equation}\label{crucineqtwo} \text{ for all } n\ge 0 \text{ and all } i=1,\ldots,k \text{ it holds }  \beta_{i,n}-\alpha_{i,n}\ge \beta_{i,n+1}-\alpha_{i,n+1} \text{ and } \alpha_{i,n}\le 0\le\beta_{i,n}\end{equation}

We proceed by induction.
Both $\alpha_{i,0},\beta_{i,0}$ are finite, as $x_0$ is finitely supported. Moreover $\pm b_i\notin S$ implies $\alpha_{i,0}\le 0 \le\beta_{i,0}.$ Assume the assertion holds for some $n\ge 0$. Fix $i$.
Since \(\norm {b_i}=1\),
\[
 \alpha_{i,n}\le s_i:=\ip{b_i}{x_n}
 =\sum_{j\in\supp b_i}b_i(j)^2\frac{x_n(j)}{b_i(j)}\le\beta_{i,n}.
\]
Since the supports of the \(b_i\) are pairwise disjoint and
\(c\ge0\), for every \(j\in\supp b_i\) we have
\[
 0\le x_{n+1}(j)
 =\big(x_n(j)-s_ib_i(j)-\ip c{x_n}c(j)\big)_+
 \le\big(x_n(j)-s_ib_i(j)\big)_+.
\]
When \(b_i(j)>0\), we obtain either $x_{n+1}(j)=0$ or 
\(0\le x_{n+1}(j)/b_i(j)\le x_n(j)/b_i(j)-s_i\le \beta_{i,n}-s_i\). Consequently $0\le \beta_{i,n+1}\le \beta_{i,n}-s_i$. Similarly, from the case $b_i(j)<0$ we obtain $\alpha_{i,n}-s_i\le \alpha_{i,n+1}\le 0$. These two inequalities conclude the induction step. 

Now let $M_i=\beta_{i,0}-\alpha_{i,0}$.  From \eqref{crucineqtwo} follows that $-M_i\le \alpha_{i,n}\le\beta_{i,n}\le M_i$ for all $i=1,\ldots,k $ and all $n\ge 0$.
Thus we obtain \[
 0\le x_n(j)\le M_i|b_i(j)|
 \quad \text{ for all } j\in\supp b_i,\ i=1,\ldots,k,\ n\ge0.
\]
Moreover, for $j\notin \supp b_1\cup\cdots\cup \supp b_k$ we have $x_{n+1}(j)\le x_n(j)$. Thus we conclude 
\[
 0\le x_n\le x_0+\sum_{i=1}^kM_i|b_i|\in\ell_2
 \quad \text { for all } n\ge 0.
\]
By Lemma~\ref{lem:orbits}\ref{it:weak}, \((x_n)\) converges
coordinatewise and hence, by the sequential form of the dominated convergence theorem, it converges in norm.

For arbitrary \(x_0\in S\), let \(x_0^N\) be its truncation to the
first \(N\) coordinates and put \(x_{n+1}^N=P_SP_{\widetilde V}x_n^N\).
By nonexpansiveness,
\[
 \norm{x_n-x_n^N}\le\norm{x_0-x_0^N}\xrightarrow[N\to \infty]{}0
\]
Let $\varepsilon>0$. Choose $N$ such that $\|x_0-x_0^N\|\le \frac\varepsilon3$. Thus  for all $n\ge 0$ it holds $\|x_n-x_n^N\|\le\frac\varepsilon3$ 
Since the orbit \((x_n^N)_n\) is initiated at a finitely supported vector, it  converges in norm. Thus for large enough $n_0$ it holds that $\|x_n^N-x_m^N\|\le\frac\varepsilon3$ for every $m,n\ge n_0$.
Thus \[\|x_n-x_m\|\le \|x_n-x_n^N\|+\|x_n^N-x_m^N\|+\|x_m^N-x_m\|\le\varepsilon\quad\text{ for all } m,n\ge n_0\]
Hence \((x_n)\) is Cauchy and converges in norm.
\end{proof}

\begin{proposition}\label{prop:finite}
Suppose that the support set $I$
is finite, possibly empty. Then there exists \(q\in (0,1)\) such that  for every \(x_0\in S\), the sequence
\(x_{n+1}=P_SP_Vx_n\) converges in norm to a point
\(x_\infty\in V\cap S\), and
\begin{equation}\label{eq:rate}
 \norm{x_n-x_\infty}\le
 \sqrt{\frac{1+q}{1-q}}\,q^nd_V(x_0)\quad \text{ for all } n\ge0.
\end{equation}
\end{proposition}

\begin{proof}First we claim that there exists $q\in (0,1)$ such that for all $x\in S$ it hold 
\begin{equation}\label{eq:contraction}
    d_V(P_SP_Vx)\le qd_V(x).
\end{equation}
Assume on the contrary that \eqref{eq:contraction} fails for every \(q\in(0,1)\).
By the second inequality in \eqref{eq:basic} for
\(X\to S,\ Y\to V,\ z\to x\in S\), we have
\begin{equation}\label{eq:residual}
 \norm{P_SP_Vx-x}^2+d_V(P_SP_Vx)^2\le d_V(x)^2
 \quad \text { for all } x\in S.
\end{equation}
By homogeneity and \eqref{eq:residual}, there exists a sequence \((u_j)\subseteq S\)
such that
\[
 d_V(u_j)=1,\qquad d_V(P_SP_Vu_j)\to1.
\]
Putting \(v_j=P_SP_Vu_j\), by \eqref{eq:residual} we obtain
\(v_j-u_j\to0\).

Since \(u_j-P_Vu_j\in V^\perp\), \(\norm{u_j-P_Vu_j}=1\)
and \(V^\perp\) is finite dimensional, passing to a subsequence
we may assume that
$ u_j-P_Vu_j\to c\in V^\perp,\ \norm c=1.$
Hence
\begin{equation}\label{limitc}
 (-P_Vu_j)_+=(P_Vu_j)_+-P_Vu_j=v_j-P_Vu_j
 =(v_j-u_j)+(u_j-P_Vu_j)\to c.
\end{equation}
Thus \(c\in V^\perp\cap S\), so \(\supp c\subseteq I\) is finite.
Moreover, \eqref{limitc} also implies that for all sufficiently large \(j\), \(P_Vu_j\)
is strictly negative on \(\supp c\), and hence \(v_j\)
vanishes on \(\supp c\).
But then also by \eqref{limitc}
\[
 0=\ip c{v_j}=\ip c{v_j-P_Vu_j}\to\norm c^2=1,
\]
a contradiction. This proves \eqref{eq:contraction}.

Put \(a_n=d_V(x_n)\). Since \(a_{n+1}\le qa_n\), we have
\[
 a_n+a_{n+1}\le\frac{1+q}{1-q}(a_n-a_{n+1}).
\]
Thus by \eqref{eq:residual},
\begin{align*}
 \norm{x_{n+1}-x_n}^2
 &\le a_n^2-a_{n+1}^2
 =(a_n-a_{n+1})(a_n+a_{n+1})\\
 &\le\frac{1+q}{1-q}(a_n-a_{n+1})^2.
\end{align*}
Taking square roots and summing, we obtain for all $m\ge n$
\[
 \|x_m-x_n\|\le \sum_{j=n}^{m-1}\norm{x_{j+1}-x_j}
 \le\sqrt{\frac{1+q}{1-q}}\,a_n
 \le\sqrt{\frac{1+q}{1-q}}\,q^nd_V(x_0).
\]
Taking limit $n\to \infty $ in the last inequality we see $(x_n)$ is Cauchy, and hence has a limit $x_\infty$. Since \(S\) is closed and \(d_V(x_n)\to0\), we have \(x_\infty\in V\cap S\). Now, taking limit $m\to \infty$, we obtain \eqref{eq:rate}.
\end{proof}
\begin{proposition}\label{prop:infinite}
Suppose that \(I\) is infinite. Then for every \(n\ge0\),
\[
 \sup_{x\in S,\ \norm x\le1}d_{V\cap S}((P_SP_V)^n x)=1 .
\]
\end{proposition}

\begin{proof}
Every point of \(V\cap S\) vanishes on \(I\), so the coordinate unit vectors \(e_i\), \(i\in I\), have distance $1$ from \(V\cap S\). For each fixed \(n\) we have
\begin{align}\label{orbitstdvec}
 \norm{(P_SP_V)^n e_i-e_i}&\le \sum_{j=0}^{n-1}\|(P_SP_V)^{j+1}e_i-(P_SP_V)^{j}(e_i)\|.\end{align}
Applying Lemma \eqref{lem:basic} for $X\to S, \ Y\to V, x=z=(P_SP_V)^je_i$ gives \[\|(P_SP_V)^{j+1}e_i-(P_SP_V)^je_i\|^2\le d_V((P_SP_V)^je_i)^2-d_V((P_SP_V)^{j+1}e_i)^2\le d_V((P_SP_V)^je_i)^2.\]
This moreover implies monotonicity of $d_V((P_SP_V)^je_i)$ with respect to $j.$ Thus \[\|(P_SP_V)^{j+1}e_i-(P_SP_V)^je_i\|\le d_V(e_i)\] and applying this in \eqref{orbitstdvec} gives \[\|(P_SP_V)^{n}e_i-e_i\|\le n\, d_V(e_i)=n\|P_{V^\perp}e_i\|.\]
The last tends to zero along \(I\) because $(e_i)_{i\in I}$ is weakly null and \(P_{V^\perp}\) has finite rank.  So the supremum is at least 1. It is 1, because \(d_{V\cap S}((P_SP_V)^nx)\le\norm{(P_SP_V)^nx}\le1\) on the unit ball.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:convergence}]
\ref{it:conv} If \(I\) is finite, use Proposition~\ref{prop:finite} and Lemma~\ref{lem:orbits}\ref{it:allorbits}. Otherwise \(C\ne\{0\}\), and Proposition~\ref{prop:disjoint} applies.

\ref{it:rate} Use \eqref{eq:rate} with \(\norm{P_{V^\perp}x_0}\le\norm{x_0}\) and Proposition~\ref{prop:infinite}.

\ref{it:low} If \(m-r\le1\), the disjointness condition is automatic. If \(m\le2\), then either \(C=\{0\}\) and \(I=\varnothing\), or \(r\ge1\) and \(m-r\le1\).

\end{proof}

\section{A counterexample in codimension three}\label{sec:counterexample}

When \(C\ne\{0\}\), Proposition~\ref{lem:reduction} leaves one nonnegative
normal \(c\) and \(m-r\) further directions orthogonal to it.
By Theorem~\ref{thm:convergence}, one further direction cannot prevent
norm convergence. We shall see that two can, for any prescribed
\(c\in S\) of infinite support.

Write \(T=P_SP_V\). By Lemma~\ref{lem:orbits}\ref{it:weak}, every orbit
in \(S\), together with its weak limit, forms a weakly compact set
\(K\) satisfying \(T(K)\subset K\). We begin with a simple observation
about the distance to such a set.

\begin{lemma}\label{lem:compactness}
Let \(V\) be a closed subspace and \(K\) a nonempty weakly compact
subset of the unit ball of \(S\) such that \(T(K)\subset K\), where
\(T=P_SP_V\). For \(z,z'\in S\) with \(\norm{z'}\le\norm{z}\)
and every \(w\in V^\perp\),
\begin{equation}\label{eq:step}
 d_K(z')^2\le d_K(z)^2
 +4d_V(z)\norm{w}+2\norm{(z-z'-w)_+}.
\end{equation}
\end{lemma}

\begin{proof}
By weak compactness and weak lower semicontinuity of the norm,
there exists \(x\in K\) with \(\norm{x-z}=d_K(z)\).
Since \(Tx\in K\), \(P_Sz=z\) and \(P_S\) is nonexpansive,
\begin{align*}
 0
 &\le \norm{Tx-z}^2-\norm{x-z}^2\\
 &\le \norm{P_Vx-z}^2-\norm{x-z}^2\\
 &=2\ip{x-P_Vx}{z-P_Vz}-d_V(x)^2\\
 &\le 2d_V(x)d_V(z)-d_V(x)^2.
\end{align*}
Hence \(d_V(x)\le 2d_V(z)\). Using \(\norm{z'}\le\norm{z}\),
\(x\ge0\), \(\norm{x}\le1\) and \(w\in V^\perp\), we obtain
\begin{align*}
 d_K(z')^2-d_K(z)^2
 &\le \norm{x-z'}^2-\norm{x-z}^2
 \le 2\ip{x}{z-z'}\\
 &=2\ip{x-P_Vx}{w}+2\ip{x}{z-z'-w}\\
 &\le 4d_V(z)\norm{w}+2\norm{(z-z'-w)_+}.\qedhere
\end{align*}
\end{proof}

\begin{proposition}\label{prop:construction}
For every \(c\in S\) of infinite support there exist a closed subspace
\(V\) of codimension three with
\[
 V\cap S=\{0\},\qquad c\in V^\perp,
\]
a strictly increasing sequence of indices \(n_i\in\supp c\) and a
constant \(M>0\) such that we have
\begin{equation}\label{eq:successive}
 d_K(e_{n_{i+1}})^2\le d_K(e_{n_i})^2+\frac{M}{2^{i}}
 \qquad(i\ge1)
\end{equation}
for every nonempty weakly compact set \(K\subset S\) with
\(\norm{x}\le1\) for all \(x\in K\) and \(P_SP_V(K)\subset K\).
\end{proposition}

\begin{proof}
We join successive vectors \(v_i\) by quarter-circles and take
\(V=\ker B\cap c^\perp\), where \(B\colon\ell_2\to\R^2\) sends the
vertices of the arcs to rays of increasing angle. This order will
determine the signs of the normals used in
Lemma~\ref{lem:compactness}.

\emph{Auxiliary quantities and the choice of coordinates.}
Put \(h_i=\pi/2^{i+1}\), \(\delta_i=1-\cos h_i, \ i\ge 1\), $t_0=1$ and $t_i=\delta_it_{i-1},\, i\ge 1.$ We will have a construction on stages (enumerated by $i\ge 1$), where each stage is split into steps: stage $i$ is split into $2^i$ steps enumerated by $j=2^i-1,2^i,\ldots,2^{i+1}-2.$
At stage \(i\ge 1\), choose indices
\(m_{2^i-1},\ldots,m_{2^{i+1}-2},n_i\) in this order, always taking an
index in \(\supp c\) larger than all those previously chosen.
Require each selected entry of \(c\) to be at most \(t_{i+2}\) times
the preceding selected entry, starting with the value \(1\), i.e. $c_{m_1}\le t_3\cdot 1$.
This is possible since \(c\) has arbitrarily small positive entries
beyond every finite index. The following formula  clarifies the choice:
\[
\underbrace{
 m_1
 \overset{c_{m_2}\le t_3c_{m_1}}{<}
 m_2
 \overset{c_{n_1}\le t_3c_{m_2}}{<}
 n_1
}_{\text{stage }1}
\overset{c_{m_3}\le t_4c_{n_1}}{<}
\underbrace{
 m_3
 \overset{c_{m_4}\le t_4c_{m_3}}{<}
 m_4
 <\cdots<
 m_6
 \overset{c_{n_2}\le t_4c_{m_6}}{<}
 n_2
}_{\text{stage }2}
<\cdots.
\]
Thus
for \(j\) in stage \(i\),
\begin{equation}\label{eq:placement}
 c_{m_j}\le t_{i+2},\qquad
 c_{m_j}\le t_{i+2}c_{m_k}\quad(k<j),\qquad
 \max\{c_{n_i},c_{n_{i+1}}\}\le c_{m_j}.
\end{equation}

\emph{The quarter-circles.}
Denote \(v_i=e_{n_i}\) and \(f_j=e_{m_j}\).
At stage \(i\) divide the quarter-circle from \(v_i\) to \(v_{i+1}\)
into \(2^i\) equal arcs with successive vertices
\[
 y_{j}=\cos((j-2^i+1)h_i)v_i+\sin((j-2^i+1)h_i)v_{i+1}
 \qquad(2^i-1\le j\le2^{i+1}-2).
\]
In particular $y_{2^i-1}=v_i$.
We shall use the estimates
\begin{equation}\label{eq:mesh}
 2^i\delta_i\le\frac{\pi^2}{8}\,2^{-i},
 \qquad 4\delta_{i+2}\le\delta_i,
\end{equation}
which follow from \(1-\cos h\le h^2/2\) and
\(\delta_i=2(1+\cos h_{i+1})\delta_{i+1}\).

\emph{Construction of an operator}. We are going to construct an operator $B:\ell_2\to \R^2$, by specifying its values at the standard basis. 
Define \(\alpha_1=0\), \(\alpha_{i+1}=\alpha_i+h_i\), and prescribe, for \(j\) in stage \(i\),

\begin{equation}\label{defboper}
 p_i:=Bv_i:=t_i(\cos\alpha_i,\sin\alpha_i),\qquad
 Bf_j:=-By_j/\delta_i.
\end{equation}
Since \(\delta_i\le \delta_1=1-\cos(\pi/4)<1/2\), we have (for $j$ in stage $i$)
\begin{align}\label{eq:sizes}
 &\norm{By_j}\le\|Bv_i\|+\|Bv_{i+1}\|=t_i+t_{i+1}\le 2t_i,\qquad
 \norm{Bf_j}\le\frac{2t_{i}}{\delta_i}=2t_{i-1}\le2,\\
\nonumber & \sum_{\ell\ge k}t_\ell\le\sum_{\ell\ge k}\frac{t_k}{2^{\ell-k}}=2t_k.
\end{align}
Let $H$ denote all other indices, i.e. those outside of $\supp c$ or those in $\supp c$ which were not used. Put \(Be_k=2^{-k}p_1=2^{-k}(t_1,0)\) for $k\in H$.

Thus, for every \(r\ge1\),
\[
 Be_r=
 \begin{cases}
  Bv_i, & r=n_i,\\[4pt]
  Bf_j, & r=m_j,\quad
  2^i-1\le j\le 2^{i+1}-2,\\[6pt]
  2^{-r}p_1, & r\in H.
 \end{cases}
\]
Consequently, by \eqref{eq:sizes},
\[
 \norm{Be_r}^2\le
 \begin{cases}
  t_i^2, & r=n_i,\\
  4t_{i-1}^2, & r=m_j,\quad
  2^i-1\le j\le 2^{i+1}-2,\\
  4^{-r}t_1^2, & r\in H.
 \end{cases}
\]
Hence
\[
\begin{aligned}
 \sum_{r=1}^{\infty}\norm{Be_r}^2
 &=\sum_{i=1}^{\infty}\norm{Bv_i}^2
 +\sum_{i=1}^{\infty}
   \sum_{j=2^i-1}^{2^{i+1}-2}\norm{Bf_j}^2
 +\sum_{r\in H} 4^{-r}t_1^2\le \sum_{i=1}^{\infty}t_i^2
 +\sum_{i=1}^{\infty}2^i\cdot 4t_{i-1}^2
 +t_1^2\sum_{r=1}^{\infty}4^{-r}\\
 &\le \sum_{i=1}^{\infty}4^{-i}
 +16\sum_{i=1}^{\infty}2^{-i}
 +\frac{t_1^2}{3}<\infty.
\end{aligned}
\]
This shows that each row of $B$ is square summable sequence, hence $B$ is a bounded operator.

\emph{The subspace.}
Put \(V=\ker B\cap c^\perp\) and \(q=P_{\ker B}c\). Define
 $z_j=y_j+\delta_i f_j\in S\setminus\{0\}$ for $j$ in stage $i$.
By \eqref{defboper} we have \(z_j\in \ker B\). Moreover \(\ip{c}{z_j}>0\), so we have \(q\ne0\).
Thus \(V\) is the hyperplane in \(\ker B\) with normal \(q\).
As \(B\) has rank two, \(V\) has codimension three and
\[
 V^\perp=\R c+B^*(\R^2).
\]
Moreover, every \(x\in V\cap S\) is supported on the zeros of \(c\),
where the first row of \(B\) is strictly positive. Hence \(x=0\).

\emph{The planar functionals.}
Direct calculation shows
\begin{equation}\label{eq:det}
 \det(By_j,By_{j+1})
 =\sin h_i\,\det(p_i,p_{i+1})
 =t_it_{i+1}\sin^2h_i>0.
\end{equation}
In particular, the rays through \(By_j\) occur in strictly increasing angular order
within the first quadrant, since \(\sum_i h_i=\pi/2\).

For a step \(j\) in stage \(i\) define \(u_j\in\R^2\) by
\[
 \ip{u_j}{b}=\frac{\det(b,By_j)}{t_it_{i+1}}, \ b\in\R^2.
\]
By   \eqref{eq:sizes} we have \begin{equation}\label{normu}
    |\ip{u_j}{b}|=\frac{|\det(b,By_j)|}{t_it_{i+1}}\le\frac{\|b\|\|By_j\|}{t_it_{i+1}}\le\frac{2t_i\|b\|}{t_it_{i+1}}=\frac{2}{t_{i+1}}\|b\|\ \Rightarrow \ \|u_j\|\le\frac{2}{t_{i+1}}.
\end{equation}
Moreover the angular
order gives
\begin{equation}\label{eq:signs}
 \ip{u_j}{By_k}>0\quad(k<j),\qquad
 \ip{u_j}{By_j}=0,\qquad
 \ip{u_j}{By_k}<0\quad(k>j).
\end{equation}
Moreover, \(\ip{u_j}{By_{j+1}}=-\sin^2h_i\) by \eqref{eq:det}. Direct calculation also shows that $\ip{y_j}{y_{j+1}}=1-\delta_i.$ Hence
\[
\begin{aligned}
 \ip{B^*u_j}{y_j}
 &=\ip{u_j}{By_j}=0
 =\ip{(1-\delta_i)\,y_j-y_{j+1}}{y_j},\\
 \ip{B^*u_j}{y_{j+1}}
 &=\ip{u_j}{By_{j+1}}=-\sin^2h_i
 =\ip{(1-\delta_i)\,y_j-y_{j+1}}{y_{j+1}}.
\end{aligned}
\]
Thus $B^*u_j-((1-\delta_i)y_j-y_{j+1})\perp\spn\{y_j,y_{j+1}\}=\spn\{e_{n_i},e_{n_{i+1}}\}$. Thus we obtain
\begin{equation}\label{eq:chord}
 (B^*u_j)_k=((1-\delta_i)y_j-y_{j+1})_k
 \qquad\text{for  \(k=n_i,n_{i+1}\).}
\end{equation}
\emph{Normals.}
For $j$ in stage $i$ put 
\begin{equation}\label{eq:normal}
 w_j=B^*u_j+\frac{\delta_i}{c_{m_j}}\,c\in V^\perp.
\end{equation}
Since \(\ip{B^*u_j}{e_{m_j}}=\ip{u_j}{Bf_j}=0\), we have \begin{equation}\label{wfirst}(w_j)_{m_j}=\delta_i.\end{equation}
Since \(c\ge0\) and \(e_{n_\ell}=v_\ell=y_{2^\ell-1}\), by \eqref{eq:signs}
we have

\begin{align}\label{wthird}
 (w_j)_r
 &\ge\ip{B^*u_j}{e_r}
 =\ip{u_j}{Be_r}
 =
 \begin{cases}
 -\dfrac{1}{\delta_s}\ip{u_j}{By_k}>0,
 & r=m_k,\ k>j,\ \text{\(k\) in stage \(s\ge i\)},\\[8pt]
 \ip{u_j}{By_{2^\ell-1}}>0,
 & r=n_\ell,\ \ell<i,\\[6pt]
 2^{-r}\ip{u_j}{By_1}\ge0,
 & r\in H.
 \end{cases}
\end{align}
 For \(d<j\), by \eqref{normu},\eqref{eq:sizes}, \eqref{eq:mesh} and  \eqref{eq:placement}
we have,
\[
 \lvert\ip{u_j}{Bf_d}\rvert\le \|u_j\|\|Bf_d\|
 \le\frac2{t_{i+1}}\cdot2
 =\frac{4\delta_{i+2}}{t_{i+2}}\le\frac{\delta_i}{t_{i+2}}
 \le\frac{\delta_i c_{m_d}}{c_{m_j}}.
\]
Hence
\begin{equation}\label{wsecond}
 (w_j)_{m_d}
 =\ip{u_j}{Bf_d}
 +\frac{\delta_i c_{m_d}}{c_{m_j}}\ge0.
\end{equation}
Now observe that $
 \operatorname{supp}z_j\subseteq\{n_i,n_{i+1},m_j\},
 \
 \operatorname{supp}y_{j+1}\subseteq\{n_i,n_{i+1}\}.$ We have $(z_j-y_{j+1})_{m_j}=\delta_i, $ so by \eqref{wfirst} $(z_j-y_{j+1}-w_j)_{m_j}=0.$ Combining this with \eqref{wsecond} and \eqref{wthird} we obtain \[
\operatorname{supp}(z_j-y_{j+1}-w_j)_+
\subseteq\{n_\ell:\ell\ge i\}.
\]For \(r\in\{n_i,n_{i+1}\}\), by \eqref{eq:chord}
and \eqref{eq:normal}, we have
\begin{align}\label{smallni}
 (z_j-y_{j+1}-w_j)_r
 &=(y_j-y_{j+1})_r-(B^*u_j)_r
 -\frac{\delta_i c_r}{c_{m_j}}\\
 \nonumber &=(y_j-y_{j+1})_r
 -\big((y_j-y_{j+1})_r-\delta_i(y_j)_r\big)
 -\frac{\delta_i c_r}{c_{m_j}}
 =\delta_i(y_j)_r-\frac{\delta_i c_r}{c_{m_j}}
 \le\delta_i(y_j)_r.
\end{align}
For $\ell\ge i+2$, \begin{equation}\label{largenl}(z_j-y_{j+1}-w_j)_{n_\ell}=(-w_j)_{n_\ell}\le -\ip{B^*u_j}{v_\ell}=-\ip{u_j}{Bv_\ell}\le \frac{2}{t_{i+1}}\cdot t_\ell.\end{equation} Thus using \eqref{smallni}, \eqref{largenl} and \eqref{eq:sizes} we obtain
\begin{align}\label{eq:domination}
\nonumber\| (z_j-y_{j+1}-w_j)_+\|
 \le &\left\|\delta_i y_j+
 \frac2{t_{i+1}}\sum_{\ell\ge i+2}t_\ell v_\ell\right\|\\ \le &\delta_i+\frac{2}{t_{i+1}}\sum_{\ell\ge i+2}t_\ell\le \delta_i+\frac{2}{t_{i+1}}\cdot2t_{i+2}=\delta_i+4\delta_{i+2}\le 2\delta_i.
\end{align}
Since \(z_j\in\ker B\), writing $
\theta=(j-2^i+1)h_i
 $, \eqref{eq:placement} gives
\begin{align*}
 \nonumber d_V(z_j)=\frac{\ip{q}{z_j}}{\norm{q}}
 =\frac{\ip{c}{y_j}+\delta_i\ip{c}{f_j}}{\norm{q}}
 &=\frac{c_{n_i}\cos\theta+c_{n_{i+1}}\sin\theta
 +\delta_i c_{m_j}}{\norm{q}}\\
 &\le\frac{(2+\delta_i)c_{m_j}}{\norm{q}}
 \le\frac{3c_{m_j}}{\norm{q}}
 =O(c_{m_j}) 
 \end{align*}and\begin{align*}\nonumber
 \norm{w_j}&\le \norm{B}\norm{u_j}+\frac{\delta_i\norm{c}}{c_{m_j}}\le\frac{2\norm{B}}{t_{i+1}}
 +\frac{\delta_i\norm{c}}{c_{m_j}}=\frac{2\delta_{i+2}\norm{B}}{t_{i+2}}
 +\frac{\delta_i\norm{c}}{c_{m_j}}\\ &\le
\frac{\delta_i\norm{B}}{c_{m_j}}
 +\frac{\delta_i\norm{c}}{c_{m_j}} =O\left(\frac{\delta_i}{c_{m_j}}\right),
\end{align*}
where we used \(c_{m_j}\le t_{i+2}=\delta_{i+2}t_{i+1}\).
Consequently,
\begin{equation}\label{eq:cost}
 d_V(z_j)\norm{w_j}=O(\delta_i).
\end{equation}
\emph{Conclusion.}
Let \(K\) satisfy the hypotheses of the proposition.
Since \(\norm{y_{j+1}}=1\le\norm{z_j}\),
Lemma~\ref{lem:compactness} applied to \(z\to z_j,\ z'\to y_{j+1}\) and \(w\to w_j\),
together with \eqref{eq:domination} and \eqref{eq:cost}, gives
\begin{align*}
 d_K(y_{j+1})^2
 &\le d_K(z_j)^2+4d_V(z_j)\norm{w_j}
 +2\norm{(z_j-y_{j+1}-w_j)_+}\\
 &=d_K(z_j)^2+O(\delta_i).
\end{align*}
For every \(x\in K\), positivity and \(f_j\perp y_j\) give
\[
 \norm{x-z_j}^2
 =\norm{x-y_j}^2+\delta_i^2-2\delta_i\ip{x}{f_j}
 \le\norm{x-y_j}^2+\delta_i^2.
\]
Therefore $d_K(z_j)^2\le d_K(y_j)^2+\delta_i^2$, so 
\[
 d_K(y_{j+1})^2\le d_K(y_j)^2+\delta_i^2+O(\delta_i)\le d_K(y_j)^2+ Q\delta_i,
\]
for an absolute constant $Q$ independent of $i,j,K$.
Summing over $j=2^i-1,\ldots,2^{i+1}-2$   and using the first inequality in 
\eqref{eq:mesh} we conclude \[d_K(v_{i+1})^2\le d_K(v_i)^2+2^i Q \delta_i\le d_K(v_i)^2+\frac{\pi^2Q}{8}\frac{1}{2^i}. \]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counterexample}]
Take \(V\), \((n_i)\) and \(M\) from Proposition~\ref{prop:construction}.
Fix \(i\) and denote
\[
 x_m=(P_SP_V)^me_{n_i},\qquad
 K_i=\{x_m:m\ge0\}\cup\{0\}.
\]
By Lemma~\ref{lem:orbits}\ref{it:weak}, \(x_m\rightharpoonup0\)
since \(V\cap S=\{0\}\).  Thus \(K_i\) is a weakly compact subset and since $P_SP_V$ is nonexpansive, it is also contained in the unit ball of \(S\). Clearly $K_i$ satisfies \(P_SP_V(K_i)\subset K_i\). Hence we may apply Proposition \ref{prop:construction} for $K_i.$

Since \(e_{n_i}\in K_i\), i.e. $d_{K_i}(e_{n_i})=0$, summing \eqref{eq:successive} gives
\begin{equation}\label{eq:orbitdistance}
 d_{K_i}(e_{n_k})^2
 \le M\sum_{\ell=i}^{k-1}2^{-\ell}
 \le \frac{M}{2^{i-1}}
 \quad \text{ for } k\ge i.
\end{equation}
Fix \(N\ge1\). As the orbit norms are nonincreasing,
\[
 K_i\subset
 \{x_0,\ldots,x_{N-1}\}\cup\{x:\norm x\le\norm{x_N}\}.
\]
Consequently,
\[
 d_{K_i}(e_{n_k})\ge
 \min\left\{
 \min_{0\le m<N}\norm{e_{n_k}-x_m},
 \,1-\norm{x_N}
 \right\}.
\]
Since \(e_{n_k}\rightharpoonup0\), for each fixed \(m\) we have
\[
 \norm{e_{n_k}-x_m}^2\xrightarrow[k\to\infty]{}1+\norm{x_m}^2\ge1 .
\]
Letting \(k\to\infty\) and using \eqref{eq:orbitdistance}, we obtain
\[
 1-\norm{x_N}
 \le\liminf_{k\to\infty}d_{K_i}(e_{n_k})
 \le\sqrt{\frac{M}{2^{i-1}}} .
\]
As \(N\) was arbitrary,
\[
 1-\sqrt{\frac{M}{2^{i-1}}}
 \le\inf_{m\ge0}\norm{(P_SP_V)^me_{n_i}}\le1 .
\]
This proves the asserted limit. 

Finally, put \(r=\dim\spn(V^\perp\cap S)\).
Since \(c\in V^\perp\cap S\) is nonzero, \(r\ge1\).
If \(r\ge2\), then \(3-r\le1\), so
Theorem~\ref{thm:convergence}\ref{it:low} implies that every orbit
converges in norm, a contradiction.
Therefore \(r=1\) and \(V^\perp\cap S=\R_+c\).
\end{proof}

\section{Higher codimensions}\label{sec:higher}

Theorem~\ref{thm:counterexample}, together with the Comparison
principle, allow us to extend the counterexample to higher
codimensions, prescribing also the cone of nonnegative normals. Compare with the positive results in Theorem \ref{thm:convergence}.

\begin{corollary}\label{cor:higher}
Let $C\subseteq S$ be a cone and put
\[
 L=\spn C,\qquad r=\dim L,\qquad
 I=\bigcup_{c\in C}\supp c.
\]
Suppose that $C=L\cap S$, $r<\infty$ and $I$ is infinite.
Then for every integer $m\ge r+2$ there exists a closed
subspace $V$ of $\ell_2$ of codimension $m$ such that
\[
 V^\perp\cap S=C,\qquad V\cap S=\{0\},
\]
and, for some $x_0\in S$, the sequence
$x_{n+1}=P_SP_Vx_n$  does not
converge in norm.
\end{corollary}
\begin{proof}
Choose a basis $a_1,\ldots,a_r$ of $L$ consisting of elements
of $C$ and put $c=a_1+\cdots+a_r$. Clearly, $\supp c=I$.

Put $k=m-r-1\ge1$. Partition $\mathbb N$ into pairwise
disjoint sets $J_1,\ldots,J_k$ such that each $J_i\cap I$
is infinite and $\mathbb N\setminus I\subseteq J_1$. In particular $J_i\subseteq \supp c$ for $i\ge 2.$
Denote by $c_i$ the restriction of $c$ to $J_i$, extended
by zero elsewhere.
We would consider $\ell_2(J_i)$ as subspaces of $\ell_2$.

Since each $c_i$ has infinite support, applying
Theorem~\ref{thm:counterexample} in $\ell_2(J_i)$, we obtain
a closed subspace $U_i$ of codimension three such that
\[
 U_i\cap S=\{0\},\qquad U_i^{\perp_{\ell_2(J_i)}}\cap S=\R_+c_i,
\]
and norm convergence is not universal for
$\{S\cap\ell_2(J_i),U_i\}$ (actually the latter fact will be needed only for $i=1$).
Here $U_i^{\perp_{\ell_2(J_i)}}$ is taken in $\ell_2(J_i)$.

Since $c_i\in U_i^{\perp_{\ell_2(J_i)}}$, the space
$U_i^{\perp_{\ell_2(J_i)}}\cap c_i^{\perp_{\ell_2(J_i)}}$ is two-dimensional.
Put $
 F_1=U_1^{\perp_{\ell_2(J_1)}}\cap c_1^{\perp_{\ell_2(J_1)}}$
and, for $i=2,\ldots,k$, choose an arbitrary one-dimensional
subspace $F_i$ of $U_i^{\perp_{\ell_2(J_i)}}\cap c_i^{\perp_{\ell_2(J_i)}}$.
Clearly $\R c_1\oplus F_1=U_1^{\perp_{\ell_2(J_1)}}$ and for every $i=1,\ldots,k$,
\begin{align}\label{directsum}
 \R_+c_i\subseteq(\R c_i\oplus F_i)\cap S
 \subseteq U_i^{\perp_{\ell_2(J_i)}}\cap S=\R_+c_i.
\end{align}
Set
\[
 F=F_1\oplus\cdots\oplus F_k,\qquad
 \widetilde V=(\spn\{c_1,\ldots,c_k\}\oplus F)^\perp,
 \qquad V=(L+F)^\perp.
\]
First we show that norm convergence is not universal for $\{S,\widetilde V\}$. We have \[
\widetilde V
=\left(\bigoplus_{i=1}^k(\mathbb Rc_i\oplus F_i)\right)^\perp=\bigoplus_{i=1}^k(\mathbb Rc_i\oplus F_i)^{\perp_{\ell_2(J_i)}},
\]
Observe that $(\R c_1\oplus F_1)^{\perp_{\ell_2(J_1)}} \cap S=U_1\cap S=\{0\}$. Moreover $(\R c_i\oplus F_i)^{\perp_{\ell_2(J_i)}}\cap S=\{0\}$ for $i\ge 2$, as $c_i$ has strictly positive components on $J_i$ for $i\ge 2$. Thus $\widetilde V\cap S=\{0\}.$

As the projections act separately on each block, and norm convergence is not universal for $\{S\cap\ell_2(J_1),U_1\}$, i.e. for $\{S\cap\ell_2(J_1),(\R c_1 \oplus F_1)^{\perp_{\ell_2(J_1)}}\}$, we conclude
norm convergence is not universal for $\{S,\widetilde V\}$.

Since $\R c_i\oplus F_i, \ i=1,2,\ldots,k$ have disjoint supports  and \eqref{directsum}, we have
\[
 \widetilde V^\perp\cap S
 =\left(\bigoplus_{i=1}^k(\R c_i\oplus F_i)\right)\cap S=\sum_{i=1}^k\big((\R c_i\oplus F_i)\cap S\big)
 =\R_+c_1+\cdots+\R_+c_k.
\]
Now let $w\in V^\perp\cap S$. Thus by the definition of $V$, $w=v+f\ge0$, where $v\in L$ and $f\in F$.
Choosing $t>0$ such that $v\le tc$ (this is always possible by the definition of $c$), we obtain
\[
 tc+f\in\widetilde V^\perp\cap S
 \subseteq\spn\{c_1,\ldots,c_k\}.
\]
Since $F\perp\spn\{c_1,\ldots,c_k\}$, we obtain that
$f=0$. Consequently, $w=v\ge 0$, so $w\in L\cap S=C.$ Thus $V^\perp\cap S\subseteq C$. As $C=L\cap S\subseteq (L+F)\cap S=V^\perp\cap S$, we obtain $V^\perp \cap S=C.$

Similarly, if $h\in L\cap F$, we have $tc+h\ge 0$ for some $t>0$ and so $tc+h\in \widetilde V^\perp \cap S\subseteq \spn\{c_1,\ldots,c_k\}$. Thus $tc+h\perp F$, so $h=0$ and $L\cap F=\{0\}.$
Hence $ \operatorname{codim}V
 =r+\dim F=r+2+(k-1)=m.$
 
Finally, observe that the expression $
 \sum_{j=1}^r|\ip{a_j}{x}|+\norm{P_Fx}$
depends only on $P_{V^\perp}x$ (as each summand comes from a projection onto a subspace of $V^\perp$) and defines a norm on
$V^\perp$.  The same is true of $d_V(x)$.
Consequently, by equivalence of norms in finite-dimensional
spaces, for every $x\in S$ we have
$d_V(x)
 \asymp\sum_{j=1}^r\ip{a_j}{x}+\norm{P_Fx}$ 
 
 The same observation applies to
$\widetilde V^\perp$, with $a_1,\ldots,a_r$ replaced
by $c_1,\ldots,c_k$.
Hence, for every $x\in S$ it holds
\begin{align*}
 d_V(x)
 &\asymp\sum_{j=1}^r\ip{a_j}{x}+\norm{P_Fx}
 =\ip cx+\norm{P_Fx}
 =\sum_{i=1}^k\ip{c_i}{x}+\norm{P_Fx}
 \asymp d_{\widetilde V}(x).
\end{align*}
Thus $d_V\asymp d_{\widetilde V}$ on $S$, so 
Lemma~\ref{lem:comparison} implies that $V\cap S=\{0\}$ and  norm convergence of the method of alternating projections for $\{S,V\}$ is not universal.
\end{proof}
\section{Further directions}
There are several natural questions arising: 
\begin{enumerate} \item Could the positive theorem be extended to affine subspaces? \item  What positive results could be obtained in Hilbert lattices beyond $\ell_2(\mathbb{N},\R)$?

\end{enumerate}

 Moreover, in the proof of Proposition \ref{prop:finite} the existence of such $q$ is derived by contradiction. Could we have some effective construction?

Finally, could some more precise and useful criterion for finite-codimensional spaces $V$ be obtained, which tells whether the algorithm of alternating projections for $\{S,V\}$ converges in norm? In particular, can we obtain a characterization of convergence in codimension three when $V^\perp\cap S$ is a ray
generated by a vector of infinite support?

\end{document}